\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={Counting solutions over localised orders in number fields},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}

\allowdisplaybreaks[2]
\title{\bfseries Counting solutions over localised orders\\in number fields}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For any number field admitting an inert prime, we construct
one arbitrarily sparse recursive set of primes whose inversion
in every order lets a polynomial in \(k\) unknowns count the
distinct outputs of a program, simultaneously for all \(k\ge2\).
We select \(2k+1\) primes per output and use a weighted sum to
force every coordinate to come from the same step.
A finiteness theorem for unit equations controls entries of
degree at least three, while comparison of conjugates excludes
quadratic entries.
Every infinite subset of the resulting points is Zariski dense.
The same counts persist in an infinite tower of selected orders,
whereas interpolation in varying totally real fields gives
arbitrarily many integral points even at negative instances.
\end{abstract}
\section*{AI Disclosure}
The author proposed the problem and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote the manuscript and ran the example checks.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage

\section{Introduction}

How many solutions can a fixed family of polynomial equations
have when we allow denominators from a very thin set of primes?
Consider two rational numbers \(x_1,x_2\) satisfying
\[
       x_1-9x_2=44092,\qquad x_2=1051+5250Z .
\]
We ask for a point \((Z,V)\) on the plane quintic
\[
              Vx_1(x_1-210)x_2(x_2-210)=1.
\]
Allowing five particular prime divisors in the denominators
gives the point with \(Z=-1/37\) in
Example~\ref{ex:arr50}. Admitting one point can create many
others, especially if the ring contains algebraic integers.
We will choose primes so that we know exactly which points
enter at each step, in every dimension.

\subsection{Background}

Poonen~\cite{Poonen03} obtained undecidability for large
subrings of the rationals using multiples of a point on
an elliptic curve. Poonen and Shlapentokh~\cite{PS35}
constructed Diophantine models over large subrings of
number fields. Eisentr\"ager, Everest and
Shlapentokh~\cite{EES} studied complementary sets of primes
and the densities of the sets inverted.
Miller~\cite[Theorem 4.1]{RM19} showed that every Turing
degree contains a set of primes whose halting problem
reduces one-to-one to solubility over the corresponding
subring of \(\Q\). We ask for the exact number of points
in a specified number of variables, using the same prime
choices for all these numbers of variables.

The distinction between integers and rings admitting
denominators is important here. Sun and Xie~\cite[Theorem 1.1]{SX}
give representations of computably enumerable sets with
three integer unknowns and a nonnegative fourth unknown,
and with five unrestricted integer unknowns.
Our ternary and quaternary forms have a separate condition
on the prime divisors of one coordinate. Removing this
condition leaves infinitely many primitive solutions at
every input. The present construction does not establish
undecidability in three or four unrestricted integer variables.

The descent to orders uses the inclusion of the rational
subring and the embedding in the maximal order, as in
the treatment of finitely generated subrings
in~\cite[Lemma 7.1]{ZhuNF}. Here infinitely many primes
are inverted. For a fixed finite set of primes, effective
bounds of Gy\H ory and Yu~\cite{GY36} allow us to compute
the unit solutions. As the primes vary we use two other
facts. The first is a height estimate following Zhang
and Pasten~\cite{ZRad36,Pasten36}. We give the argument
for bounded support in Section~\ref{sec:smallrad36}.
The second is the finiteness theorem of Evertse,
Gy\H ory, Stewart and Tijdeman~\cite{EGST50} for unit
equations with more than two solutions up to equivalence.
It proves termination of a search in which each individual
test is effective. To prescribe the splitting of the new
primes we use the unconditional result of Frei and
Tinkov\'a~\cite[Theorem 1.4]{FT50} on linear forms with
prescribed Frobenius classes.

\subsection{Main theorems}

Let \(K\) be a number field admitting an inert rational
prime. This includes every field of prime degree and every
cyclic field. Let \(\mathcal O\) be an order in \(K\),
and let \(\mathcal O_S\) denote its localisation by the
rational primes in \(S\). For a program \(i\) on input
\(e\), write \(W_{i,e}\) for its set of distinct outputs
and \(n=(i+e)(i+e+1)/2+e\).
The following statements give the versions without an
oracle of the main results.

\begin{restated}{th:joint50}
For every computable nondecreasing unbounded counting
bound there is a recursive prime set \(S\) below that
bound. For every \(k\ge2\) the degree \(2k+1\) equation
of Definition~\ref{def:arr50} satisfies
\[
 X_{k,n}(\mathcal O_S)=X_{k,n}(\Z[1/p:p\in S]),
     \qquad \# X_{k,n}(\mathcal O_S)=\# W_{i,e}.
\]
Every infinite subset of these points is Zariski dense.
The same result holds in infinitely many further fields
of each degree at least two and every signature beyond
a computable input bound for each field.
\end{restated}

A program can print just once on halting. Thus even with
at most one solution promised, solubility in two variables
over each of these rings is undecidable. In one variable
factorisation suffices. For \(k\ge3\) density of every
infinite subset means in particular that no curve or other
proper closed subset can carry infinitely many of the
points. The degree is minimal among hypersurfaces in the
same complex isomorphism class, by
Proposition~\ref{prop:degree50}.

\begin{restated}{th:tower50}
The same prime choices work in the localisation of an
explicit increasing union of orders whose fraction field
is an infinite algebraic extension of \(K\). Membership
in this ring and solubility of one-variable equations
are decidable in a computable presentation of the field.
\end{restated}

At each new layer the order is chosen by testing a finite
list at the prime five. Proposition~\ref{prop:exception50}
constructs a totally real field of degree six to illustrate
how the count can fail when using the maximal order.

\begin{restated}{th:hom50}
One can choose \(S\) so that the degree \(2k+1\)
homogenisation in \(k+1\) integer variables has exactly
\(\# W_{i,e}\) solutions with last coordinate a product
of \(2k+1\) distinct primes in \(S\). These solutions
are primitive.
\end{restated}

A different conclusion holds if we may choose the number
field after fixing the inputs. The integral points can
then appear even before any primes are inverted.

\begin{restated}{th:force50}
For any finite collection of inputs and arities and any
\(J\ge1\), a single totally real number field can be chosen
so that each of those equations has at least \(J\) points
over its ring of integers. One may prescribe finitely many
inert primes. The field has symmetric normal group and
can have any sufficiently large degree divisible by a
computable integer depending on the data.
\end{restated}

The proof in Section~\ref{sec:force50} interpolates a
monic polynomial at finitely many rational arguments to
make the corresponding linear factors units. A theorem
on primes in arithmetic progressions over finite fields
then permits the prescribed factorisation types.
This also works for systems of affine forms with no
fixed prime divisor of their product.

\begin{figure}[htbp]
\centering
\begin{tabular}{@{}rrrrr@{}}
\toprule
\(k\)&Degree&\(q\)&Nonempty assignments&Passing the test\\
\midrule
2&5&37&8&1\\
3&7&167&63&1\\
4&9&719&624&1\\
\bottomrule
\end{tabular}
\caption{The test in Lemma~\ref{lem:select50}(iii) at \(n=0\)
for \(K=\Q,\ f=D=1\). Each weight can be omitted or placed
at any one of the \(k\) positions. Of the \((k+1)^k-1\)
nonempty assignments only the intended one gives a sum
divisible by \(q\). The first row uses the point of
Example~\ref{ex:arr50}.}
\label{fig:checks50}
\end{figure}

Figure~\ref{fig:checks50} illustrates the step that prevents
coordinates from different outputs from forming a new point.
The proof has to exclude further unit solutions first.
We handle the number field in Section~\ref{sec:descent50}
and the rational functions of the prospective primes in
Section~\ref{sec:select50}. Section~\ref{sec:many50}
then constructs the support and proves the counting statements.

\section[Height at bounded prime support]{A height bound with a bounded number of prime divisors}
\label{sec:smallrad36}

We need a uniform estimate while the primes in a unit equation
vary. The number of primes can be held fixed during each search.
R.~Zhang~\cite{ZRad36} gives a stronger result without this
restriction. H.~Pasten~\cite[Theorem 1.1]{Pasten36} gives a
quantitative improvement. We include a proof of just the special
case needed here. It uses Zhang's interpolation by finite
differences and Pasten's weighted evaluation set, determinant
and congruence corrections~\cite[Lemmas 2.1, 3.1 and \S5]{Pasten36}.
We keep the interpolation dimension fixed, so a fixed number
of boxes suffices for all the rounding errors. This avoids any
estimate for a product of valuations. A finite trigonometric
polynomial will suffice to choose the interpolation prime.

\begin{lemma}\label{lem:rad36}
Fix \(s\ge1\) and \(\varepsilon>0\). For coprime positive
integers \(a,b\) put \(c=a+b\), \(R=\operatorname{rad}(abc)\)
and \(H=\log c\). If \(\omega(abc)\le s\), then
\[
                         H<R^\varepsilon
\]
for all sufficiently large \(R\), uniformly in the primes.
Consequently \(H\le X^{o(1)}\) uniformly when
\(\omega(abc)\le s\) and all primes of \(abc\) are at most \(X\).
In particular the absolute values of the prime exponents in
rational solutions of \(u+v=1\) supported on any such set of
at most \(s\) primes are bounded by \(X^{o(1)}\).
\end{lemma}

\begin{proof}
Take \(0<\varepsilon\le1\) and fix an integer
\(m>3000/\varepsilon\). We first establish the interpolation
estimate with this fixed \(m\). Multi-indices are nonnegative,
\(|y|=\sum_i y_i\), and \(w^y=\prod_i w_i^{y_i}\), with
\(0\le i<m\).

\paragraph{An evaluation set.}
For a prime \(q\) and integers \(v_i\equiv i\bmod m\),
\(|v_i|\le mq/2\), set
\[
 D=(m+1)q,\qquad K=(m+2)q,\qquad
 V=\{(x,y)\in\Z\times\mathbb N^m:
          |y|\le K,\ 0\le mqx+v\cdot y<K\}.
\]
Write \(\mathcal V\) for \(V\) together with its translate
by one in the \(x\)-direction. Give \(x\) weight \(q\) and
each \(y_i\) weight one. Evaluation on \(V\) is injective on
rational polynomials of weight less than \(D\).

Indeed, suppose such a nonzero polynomial \(P\) vanishes on \(V\).
On the larger set given by \(y\ge0,\ mqx+v\cdot y\ge0\),
its values have bounded denominators and some value is nonzero,
by first varying \(x\) and then the \(y_i\).
Scale \(P\) so these values are integral and at least one
is prime to \(q\). On \(\F_q[u,T_0,\ldots,T_{m-1}]\) define
a linear functional by sending \(u^jT^y\) to zero unless
\(j\equiv v\cdot y\bmod mq\), in which case use
\[
                 P((j-v\cdot y)/(mq),y)\bmod q .
\]
This functional is nonzero. For nonnegative \(a_i\equiv v_i\bmod mq\)
consider the ideal
\[
 I=(u^m-1,\ u^{a_i}T_i-1\ (0\le i<m)).
\]
Multiplication of a monomial by \(u^{mq}-1\) gives a
first difference in \(x\) under the functional. Each factor
\(u^{a_i}T_i-1\) gives a difference shifting \(y_i\) by one
and \(x\) by \((a_i-v_i)/(mq)\). These operations preserve
the support congruence and lower polynomial weight by at
least \(q\) and one, respectively, before reduction.
Since \((u^m-1)^q=u^{mq}-1\), any product of \(K\)
generators has enough such differences to annihilate \(P\),
even after leaving at most \(q-1\) factors of \(u^m-1\)
unpaired with a full block. Thus the functional kills \(I^K\).

With subscripts read cyclically, the same ideal is generated by
\(T_0-1\) and the \(uT_i-T_{i-1}\). Both presentations
impose \(u^m=1\) and \(T_i=u^{m-i}\) and follow from them.
The \(T_i\) therefore span the quotient by \(I\).
Reducing coefficients successively modulo \(I\) shows that
modulo \(I^K\) it suffices to take one \(T_i\) times fewer than
\(K\) of the latter generators. Every monomial so obtained
has \(j<K\) and \(|y|\le K\). Whenever the support congruence
holds it evaluates at a point of \(V\). This would make
the functional zero, proving injectivity.

\paragraph{The determinant estimate.}
Call a rational number a \(Q\)-unit if its numerator and
denominator are prime to the integer \(Q\ge2\). Suppose
\(z,w_i\) are \(Q\)-units with \(z\ne1\) and
\[
 z\equiv1\bmod Q^q,\qquad
 \rho_i w_i\equiv\rho_*\bmod Q ,
\]
where the \(\rho_i,\rho_*\) are positive integer \(Q\)-units
at most \(\exp(t)\), with \(0\le t\le\log Q\).
Let \(h\) be the logarithm of the largest absolute entry
of the primitive integral vector proportional to
\((z^x w^y)_{(x,y)\in\mathcal V}\). We claim that
\begin{equation}\label{eq:radheight36}
              \frac{\log Q-t}{2}
                \le \frac hD+\frac{t}{m+1}+O_m(1).
\end{equation}
Write \(n=x+\lceil K/2\rceil\), so \(0\le n=O(D)\)
on \(\mathcal V\). The primitive entries are
\(b_{x,y}=\gamma z^n w^y\) for a single \(Q\)-unit
\(\gamma\), by primitivity. With columns indexed by \(\mathcal V\) and
multi-index binomials denoting products, take integral rows
\[
 \begin{aligned}
 A_{r,\nu}&=\binom nr\binom y\nu
                 &&(qr+|\nu|<D),\\
 B_\beta&=b_{x,y}\binom y\beta
                 \rho_*^{K-|y|}\rho^{y-\beta}
                 &&(|\beta|<D/2).
 \end{aligned}
\]
In the second row set an entry to zero unless \(y\ge\beta\).
Put \(f_i=\rho_iw_i/\rho_*\). A rational relation would give
\(P(x,y)+z^n f^y G(y)=0\), with \(P\) of weight less than
\(D\) and \(G\) of degree less than \(D/2\). Subtracting
\(z\) times this equation from its translate in \(x\) shows
that \(P(x+1,y)-zP(x,y)\) vanishes on \(V\). It is identically
zero, so comparison of top weights gives \(P=0\), and then
\(G=0\) by injectivity. The binomial bases in the two rows
imply independence.

Take a nonzero square minor using all rows. By the binomial
theorem each \(B_\beta\) is a sum of rows
\[
  \gamma\rho_*^{K-|\beta|}w^\beta
  \binom{\nu}{\beta}(z-1)^r(f-1)^{\nu-\beta} A_{r,\nu}
                 \qquad(r\ge0,\ \nu\ge\beta)
\]
where we extend the formula for \(A_{r,\nu}\) to all weights.
The sum truncates on the finite column set. Subtract the terms
of weight less than \(D\), using coefficients with denominators
prime to \(Q\). The remaining row is divisible by \(Q^{D-|\beta|}\)
in this localisation. Thus the original integral determinant
is divisible by \(Q^{\sum_\beta(D-|\beta|)}\).

There are \(\asymp_m D^m\) rows of the second kind and
\(O_m(D^m)\) of the first, since \(r\le m\) there.
The entries of the first kind are at most \(\exp(O(D))\),
and those of the second at most
\(2^K\exp(h+(K-|\beta|)t)\) in absolute value.
The determinant expansion, with \(N_1\) the number of second
rows, gives
\[
 \sum_\beta (D-|\beta|)(\log Q-t)
       \le N_1(h+qt)+O_m(DN_1).
\]
Here the logarithm of the factorial of the matrix size is
\(O_m(N_1\log D)\). This proves~\eqref{eq:radheight36}.

\paragraph{Congruences from a large triple.}
We allow any upper bound \(W\ge\log R\) to handle small
radicals at the same time. Suppose that along a sequence
with \(W\to\infty\) we have \(H\ge\exp(\varepsilon W)\).
Arrange \(a\le b\), let \(\alpha_k\) run through the at most
\(s\) primes of \(ab\), and write
\[
 z=-a/b=-\alpha^{e},\qquad A=\max_k|e_k|,\qquad
 (H-\log2)/W\le A\le H/\log2 .
\]
The lower bound follows from \(b\ge c/2\).
Set
\[
 d=\lfloor H/(2W)\rfloor,\quad
 Q_0=\prod_{p\mid c}p^{\lfloor v_p(c)/d\rfloor},\quad
 G=\min\{(\log A)/4,(\log Q_0)/2\}.
\]
Then \(Q_0^d\mid c\), and
\(H-dW\le d\log Q_0\le H\), hence \(W\le\log Q_0\le3W\)
for large \(W\). In particular \(G\ge\varepsilon W/8\).

For \(1\le j<\sqrt A\) round the components of \(je/A\)
to form an integral vector \(b(j)\). Partition the error
vectors \(b(j)-je/A\) into \(O_{m,s}(1)\) boxes of side
at most \(1/m\). Group the pairs
\[
                (j,\rho),\qquad 1\le\rho\le Q_0\exp(-G),
\]
by box and by the residue of \(\rho\alpha^{b(j)}\) modulo
\(Q_0\). One group has
\(N\gg_{m,s}\sqrt A\exp(-G)\ge c_{m,s}A^{1/4}\) members
for some \(c_{m,s}>0\). Its \(j\)'s are distinct, since for
fixed \(j\) the allowed \(\rho\)'s are distinct modulo \(Q_0\).
Their gcd with \(Q_0\) is the same for all \(\rho\), as
\(\alpha^{b(j)}\) is a unit there. Divide all corrections
\(\rho\) and \(Q_0\) by this common gcd, calling the new modulus
\(Q\) and keeping \(\rho\) for the new corrections. We now have
\[
 Q^d\mid c,\qquad 1\le\rho\le Q\exp(-G)=\exp(t),\qquad
 \rho\alpha^{b(j)}\ \text{constant and invertible modulo }Q .
\]

\paragraph{Choosing \(q\).}
Let \(J\) denote the selected set of \(j\)'s. We need a prime
\(d/4<q\le d\) for which the classes \(qj/A\) meet every open
arc of radius \(\xi=1/(4m)\) in \(\mathbb R/\Z\).
Here is a direct second moment argument. For fixed \(h\ge1\) put
\(S_h(r)=\sum_{j\in J}\exp(2\pi\mathrm i hrj/A)\).
Orthogonality over a period and periodicity give
\[
        \sum_{1\le r\le d}|S_h(r)|^2\le (A+d)hN ,
\]
since each \(j\) has at most \(h\) matches modulo \(A\)
after multiplication by \(h\).
Fix an integer \(L>1/\xi^2\). Except for
\(O_m((A+d)/N)\) integers \(r\le d\), all
\(|S_h(r)|<N/(4L)\) for \(1\le h<L\). For these good \(r\)
and every real \(\theta\), expansion of the square gives
\[
 \frac1N\sum_{j\in J}
 \frac1L\left|\sum_{h=0}^{L-1}
       \exp(2\pi\mathrm i h(rj/A-\theta))\right|^2
                    >\frac12 .
\]
Outside the indicated arc about \(\theta\), the individual
normalised squares are at most \(1/(4L\xi^2)\), by the
geometric sum formula. Thus no such arc is empty.

There are \(\gg d/\log d\) primes in \((d/4,d]\).
For completeness, writing \(\vartheta(n)=\sum_{p\le n}\log p\),
the primes between \(\lceil n/2\rceil\) and \(n\), excluding the
lower endpoint, divide \(\binom n{\lfloor n/2\rfloor}\).
Iteration gives \(\vartheta(n)\le2n\log2+O(\log n)\).
The same binomial is at least \(2^n/(n+1)\), and its valuation
at \(p\) is at most \(\lfloor\log n/\log p\rfloor\) by the
factorial formula. Hence
\(\vartheta(n)\ge n\log2-O(\sqrt n\log n)\) upon removing
higher prime powers. The asserted count follows by subtraction.
The exceptional integers are \(o(d/\log d)\), since
\(A/d=O(W)\), \(\log d=O(\log A)\) and
\(W=O_\varepsilon(\log A)\). The required prime therefore exists.

\paragraph{Final height comparison.}
Fix one selected pair \((j_*,\rho_*)\). For \(0\le i<m\)
choose a selected pair \((j_i,\rho_i)\) with
\(q(j_i-j_*)/A\) within \(\xi\) of \(i/m\) modulo one.
Set \(\lambda_i=(j_i-j_*)/A\) and
\(w_i=\alpha^{b(j_i)-b(j_*)}\).
We can choose \(v_i\equiv i\bmod m\) with
\[
           |\lambda_i-v_i/(mq)|\le1/(4mq).
\]
Since \(|\lambda_i|\le A^{-1/2}\), we have \(|v_i|\le mq/2\)
eventually. The selected congruences give
\(\rho_iw_i\equiv\rho_*\bmod Q\), and \(z-1=-c/b\)
is divisible by \(Q^q\) since \(q\le d\).

On \(\mathcal V\) the range of \(x+\lambda\cdot y\)
has length at most \(1+K/(mq)+K/(2mq)\le4\).
The exponent of \(\alpha_k\) in \(|z^xw^y|\) equals
\[
       e_k(x+\lambda\cdot y)+
           \sum_i y_i\big(b_k(j_i)-b_k(j_*)-\lambda_i e_k\big).
\]
The summands in parentheses are bounded in modulus by \(1/m\)
by the common box. Thus the range of this exponent has
length at most \(4|e_k|+2K/m\).
Subtracting each minimum exponent gives primitive integral
coordinates up to signs. Consequently
\[
               h\le4\log(ab)+2KW/m\le8H+2KW/m .
\]
Since \(H/q\le12W\) eventually, \(K/D\le2\) and
\(t\le3W\), inequality~\eqref{eq:radheight36} now yields
\[
 \varepsilon W/16\le G/2
      \le 103W/m+O_m(1).
\]
This contradicts the choice of \(m\).

Taking \(W=\log R\) gives the first assertion. Taking
\(W=s\log X\ge\log R\) and allowing arbitrarily small
\(\varepsilon>0\) gives the second, even for bounded \(R\).
Clearing denominators in \(u+v=1\),
removing the common factor and rearranging signs gives such
a coprime triple. Every prime exponent of \(u,v\) is bounded
in absolute value by \((\log c)/\log2\).
\end{proof}

For an actual computation on a given finite support one may
instead use the explicit bound of Gy\H ory and Yu~\cite[Theorem 1]{GY36}.
This separates the finite test from the asymptotic estimate.

\section[Unit pairs in number fields]{Two units at a fixed distance in a number field}
\label{sec:descent50}

Let \(K\) be a number field of degree \(d\), with ring of integers
\(\mathcal O_K\). In what follows a rational prime is inert if it is
unramified and has just one prime above it, of residue degree \(d\).
For a set \(S\) of rational primes write
\[
  R_S=\Z[1/p:p\in S],\qquad
  A_S(K)=\mathcal O_K[1/p:p\in S].
\]
In particular \(A_S(\Q)=R_S\). The assertion that \(K\) admits an
inert prime means that the group of its normal closure, acting on the
\(d\) embeddings, contains a \(d\)-cycle. This follows from Frobenius
cycle lengths and Chebotarev's theorem. The condition is decidable
by computing the finite group and its action. It holds in every
prime degree, by transitivity and Cauchy's theorem, and for all
cyclic fields. We include \(\Q\) with the trivial action.

\subsection{The exceptional entries of degree at least three}

Fix a positive integer \(\Delta\), and suppose every prime of \(S\)
is inert. The following list of possible coordinates will occur
in every arity. We write
\[
      \mathcal U_K(S)=
       \{x:x,x-\Delta\in A_S(K)^\times,\quad
                         x-1\in3 A_S(K)\}.
\]
We use this definition with \(3\mid\Delta\) and \(3\notin S\).
For finite \(S\) the list is finite and computable. Indeed
\(x/\Delta+(1-x/\Delta)=1\) is a unit equation after adjoining
the primes above \(\Delta\). The bounds of Gy\H ory and
Yu~\cite[Theorem 1]{GY36} give a finite search, followed by
the original tests. This computation on a finite support must
be distinguished from the following uniform finiteness assertion.

\begin{lemma}\label{lem:projective50}
For fixed \(K,\Delta\), there are only finitely many \(x\in K\)
such that
\[
 [\Q(x):\Q]\ge3,\qquad x,\ x-\Delta\in
                          \Q^\times\mathcal O_K^\times.
\]
In particular a finite set independent of \(S\) contains all
entries of degree at least three in \(\mathcal U_K(S)\) as \(S\)
varies over subsets of the inert primes.
\end{lemma}
\begin{proof}
Take a normal closure \(L\) of \(K\) and write \(x=a u\),
\(x-\Delta=b v\), with \(a,b\in\Q^\times\) and
\(u,v\in\mathcal O_K^\times\). The equation
\[
                 (a/\Delta)U-(b/\Delta)V=1
\]
has at least three distinct solutions in the ordinary units of
\(L\), by conjugation. Theorem 1 of Evertse, Gy\H ory, Stewart
and Tijdeman~\cite{EGST50}, applied with just the infinite places,
puts the coefficient triples in finitely many equivalence classes.
With right hand side normalised to one, equivalence permits
multiplying each coefficient by an ordinary unit. On rational
coefficients this permits just the two signs, since
\(\Q^\times\cap\mathcal O_L^\times=\{1,-1\}\).
Hence there are finitely many pairs \((a,b)\).
For each such pair the ordinary two-term unit equation has
only finitely many solutions, proving the first assertion.

For the second, the fractional ideal of a unit in \(A_S(K)\) is
a product of integral powers of the principal prime ideals
\(p\mathcal O_K\) for \(p\in S\). Removing the corresponding
rational number leaves an ordinary unit.
\end{proof}

We will never search up to a height deduced from this lemma.
At each step we will test equality of two finite lists of
higher-degree entries. Only finitely many exceptional entries
can require any new prime, so choosing all new primes sufficiently
large makes the test succeed. This use of an ineffective theorem
is compatible with a terminating algorithm.

\subsection{A weighted sum that excludes quadratic entries}

If \(K\) admits an inert prime, so does every subfield, by
multiplicativity of residue degrees. There is at most one
quadratic subfield. Indeed the compositum of two distinct ones
would be biquadratic and no element of its Galois group would
have order four.

\begin{definition}\label{def:arr50}
Fix an integer \(f\ge1\) and put \(\Delta=210f\).
For \(k\ge2\), with \(v_5\) the usual additive valuation, define
\begin{align}
 c_j&=(-9)^{j-1}\quad(1\le j\le k),\quad
 C_k=\sum_{j=1}^k c_j,\quad H_k=\sum_{j=1}^k |c_j|,\notag\\
 b_k&=v_5(d)+k,\quad m_k=\Delta 5^{b_k},\quad a_k=1+m_k/5,\notag\\
 T_k(n)&=a_k C_k+m_k (H_k+n)\quad(n\in\mathbb N).
 \label{eq:weights50}
\end{align}
Here \(\mathbb N\) includes zero. For \(k\) unknowns
\(Z_2,\ldots,Z_k,V\) put
\[
 x_j=a_k+m_kZ_j\quad(2\le j\le k),\qquad
 x_1=T_k(n)-\sum_{j=2}^k c_j x_j .
\]
Our equation is
\begin{equation}\label{eq:arr50}
            F_{k,n}:= V\prod_{j=1}^k x_j(x_j-\Delta)-1=0 .
\end{equation}
We denote the corresponding affine hypersurface by \(X_{k,n}\).
\end{definition}

Thus \(x_1\) also belongs to the class \(a_k\bmod m_k\).
The equation has degree \(2k+1\) in the unknowns and degree
two in \(n\). We have \(T_k(n)>\Delta H_k\) since
\(m_k-a_k>\Delta\). The congruence identifies its arity, since for
any \(S\) avoiding \(5\) every rational entry satisfies
\begin{equation}\label{eq:tag50}
                     v_5(x_j-1)=v_5(m_k)-1 .
\end{equation}
We always exclude primes dividing \(\Delta\) from \(S\).
The same definitions will be used in larger fields, with
\(d,f\) and the equation unchanged.

\begin{lemma}\label{lem:ordinary50}
At \(S=\varnothing\), no \(x\in\mathcal U_K(S)\) satisfies
\(x\equiv a_k\bmod m_k\mathcal O_K\) for any \(k\ge2\).
\end{lemma}
\begin{proof}
Both norms must be \(+1\), as the two units reduce to one
modulo three. But their difference is congruent modulo \(m_k\)
to \(a_k^d-(a_k-\Delta)^d\). Its valuation at five is
\(v_5(\Delta)+v_5(d)\) by the odd-prime lifting formula, since
both bases are units at five. This is strictly less than
\(v_5(m_k)\).
\end{proof}

\begin{lemma}\label{lem:quadratio50}
Let \(L\) be a number field having at most one quadratic subfield
and let the primes in \(S\) be inert in \(L\), prime to \(\Delta\).
If a solution of~\eqref{eq:arr50} over \(A_S(L)\) has
\([\Q(x_j):\Q]\le2\) for every \(j\), then the entire point
belongs to \(R_S^k\).
\end{lemma}
\begin{proof}
It suffices to prove that every \(x_j\) is rational, since
\(A_S(L)\cap\Q=R_S\), and the affine substitutions and the
reciprocal recover all coordinates. If there is a quadratic
subfield \(E\), the entries lie there. By clearing denominators,
\(A_S(L)\cap E=A_S(E)\), so the same unit and congruence
conditions hold in \(E\). Write a bar for conjugation in \(E\).

For an irrational entry \(x=x_j\) the ratios
\[
              \alpha=x/\bar x,\qquad
              \beta=(x-\Delta)/(\bar x-\Delta)
\]
are ordinary units of norm one by inertness. They are both
one modulo \(m_k\), since \(a_k,a_k-\Delta\) are units
modulo \(m_k\) and \(S\) avoids this modulus. They are distinct
and neither is one. In an imaginary quadratic field this is
impossible. A nonidentity such \(\alpha\) would have
\(m_k^2\le |N_{E/\Q}(\alpha-1)|\le4\).

In a real quadratic field the norm-one units congruent to one
modulo \(m_k\) form a cyclic group with no torsion. Let \(R>1\)
be the absolute value of its generator at a chosen real embedding,
inverting the generator if necessary. Then
\(m_k^2\le R+R^{-1}+2\), so \(R>100 H_k\) by~\eqref{eq:weights50}.
In particular \(1,|\alpha|,|\beta|\) are distinct powers of \(R\).
Solving the two ratio equations gives
\[
      x-\bar x=\Delta\frac{(\alpha-1)(1-\beta)}{\alpha-\beta}.
\]
The absolute difference of two of \(1,\alpha,\beta\) lies
between \(1-1/R\) and \(1+1/R\) times the larger absolute
value. Thus for some \(j_x\in\Z\)
\[
       0.9\Delta R^{j_x}< |x-\bar x|<1.1\Delta R^{j_x}.
\]
If there are irrational entries, take the largest \(j_x\)
among them and then the largest absolute weight \(|c_j|\) at that level.
In units of \(\Delta R^{j_x}\), this term in the conjugate
difference of \(\sum c_i x_i=T_k(n)\) has magnitude above
\(0.9|c_j|\). All the other terms together have magnitude at most
\[
         1.1\sum_{i<j}|c_i|+1.1 H_k/R
              <1.1 |c_j|/8+0.011<0.9|c_j| .
\]
This contradicts the rationality of the sum.
\end{proof}

The argument uses the same comparison of conjugate differences
as for two translated pairs, but the growing modulus now separates
all the weights, independently of the fundamental unit.
It works for every order \(\mathcal O\) of \(L\), since
\(R_S\subseteq\mathcal O[1/p:p\in S]\subseteq A_S(L)\).

\section[Selecting an entire tuple]{Adding an entire tuple of unit pairs}
\label{sec:select50}

Choose \(K\) admitting an inert prime. Let \(L_0\) be its
normal closure, choose a conjugacy class \(\mathcal C\)
acting by \(d\)-cycles and choose \(f\) with
\(L_0^{\rm ab}\subseteq\Q(\zeta_f)\), where \(L_0^{\rm ab}\)
is the maximal abelian subfield. Such a choice is effective,
for example by computing this fixed field and testing
cyclotomic inclusions until one works, by Kronecker--Weber.
Choose \(\lambda\in(\Z/f\Z)^\times\) inducing the restriction
of the class to \(L_0^{\rm ab}\). For \(K=\Q\) take \(f=1\)
and ignore this condition. Use the constants of
Definition~\ref{def:arr50}.

For a finite support \(S\) of inert primes avoiding \(\Delta\),
let \(D\) be a positive square supported on \(S\) with
\(D\equiv1\bmod f\). The choice \(D=1\) will give the ordinary
computable construction. Fix \(k,n\) and write \(T=T_k(n)\),
\(m=m_k,\ a=a_k\). In the \(k\) independent variables
\(q,A_2,\ldots,A_k\), put
\begin{equation}\label{eq:forms50}
 Q=Dq,\qquad A_1=TQ-\sum_{j=2}^k c_j A_j,\qquad
 B_i=A_i-\Delta Q,\qquad z_i=A_i/Q .
\end{equation}
We want \(q,A_i,B_i\) all prime and the only new entries of
\(\mathcal U_\Q\) to be \(z_1,\ldots,z_k\). The identity
\(\sum c_i z_i=T\) is built into the forms. We first check
that it creates no extra unit identities.

\subsection{Classifying identities}

\begin{lemma}\label{lem:identity50}
Let \(F,G\) be products of integral powers, of either sign, of
\(q,A_i,B_i\) times rational \(S\)-units. If \(F-G=\Delta\)
identically, then either both functions are constant, or
\(F=z_i\) or \(F=\Delta-z_i\) for some \(i\).
\end{lemma}
\begin{proof}
Use \(q,z_2,\ldots,z_k\) as independent variables and
\(z_1=T-\sum_{j\ge2}c_jz_j\). Comparing powers of \(q\)
shows that the homogeneous scaling exponent of each term
is zero. Thus the two functions are products of powers of
\(z_i,z_i-\Delta\) times rational \(S\)-units. These \(2k\)
linear factors are pairwise nonassociate. For \(k=2\)
this uses \(T>\Delta H_k\), and for \(k>2\) the linear
parts for different indices are nonproportional.

Reduce the identity modulo five in the rational function
field. The constants are units, and no linear factor becomes
zero. For each \(i\) the two factors become equal, and the
resulting \(k\) factors are pairwise nonassociate. Indeed all
the \(c_i\) are one modulo five and, for \(k=2\), \(T\)
is two modulo five. Since \(F=G\) after reduction, the sum
of the two exponents at each index is the same in \(F\)
and \(G\).

A pole of either function is a pole of both of the same order.
A zero of either has order zero in the other. Consequently,
at each index with a zero, one factor occurs in \(F\) to
some positive power \(h\) and the other in \(G\) to the same
power, with no poles there. At every other index only common
poles can occur. If there is no zero, \(F,G\) have the same
denominator and constant numerators, so both are constant.

Choose an index \(i\) with a zero and set \(z_i\) equal to
the endpoint \(0\) or \(\Delta\) at which \(F\) vanishes.
The restriction of \(G\) must equal \(-\Delta\).
When \(k\ge3\), all other pairs of factors on this slice
remain nonconstant and pairwise nonassociate. In the only
case requiring a check, \(k=3\), the remaining two variables
satisfy \(c_jz_j+c_lz_l=T-c_i z_i>\Delta(|c_j|+|c_l|)\).
Thus their four endpoints on the line are distinct.
Unique factorisation now removes all factors of \(G\)
outside index \(i\), hence also those of \(F\).

When \(k=2\), the other coordinate on the slice and its
translate by \(-\Delta\) are both units at five and have
strictly positive valuation at two. This follows from
\(T\equiv2\bmod5\), \(2\mid T\) and the odd weights prime
to five. Neither value is zero. Comparing valuations at
five in \(G=-\Delta\) gives \(h=1\).
The factor from index \(i\) alone now accounts for the
full valuation at two. At the other index all nonzero
exponents in \(G\) have the same sign, so none can occur.
This again removes the other index from both terms.

We are left with constant multiples of opposite factors to
the power \(h\). Comparing leading terms gives equal constants,
and their difference has degree \(h-1\), so \(h=1\).
The constant difference \(\Delta\) gives exactly the two
stated possibilities.
\end{proof}

\subsection{The prime choices}

We will optionally impose inertness in a finite list of further
fields \(K_j\) of degrees \(d_j\ge2\) with normal closures
having groups \(S_{d_j}\) in their natural actions. Assume
their polynomial discriminants are pairwise coprime, supported
on primes greater than \(10000\), and prime to \(L_0\)'s
discriminant and \(\Delta\). Assume also their normal closures
are jointly linearly disjoint over \(\Q\) together with \(L_0\),
and every prime of \(S\) is inert in these fields.
The empty list is allowed.

\begin{lemma}\label{lem:select50}
One can effectively choose the \(2k+1\) forms in~\eqref{eq:forms50}
given by \(q\) and the \(A_i,B_i\) to be distinct primes exceeding
any prescribed bound, inert in \(K\) and the listed fields,
outside \(S\) and prime to \(\Delta\). Write \(S'\) for the
union of \(S\) with these primes. Then one can require
\begin{enumerate}
\item \(A_i\equiv aDq\bmod m\) for all \(i\), with
\(z_i>\Delta\), and
\(\mathcal U_\Q(S')=\mathcal U_\Q(S)\sqcup\{z_1,\ldots,z_k\}\).
\item For \(K\) and every listed field the entries of degree
at least three in its unit list are unchanged from \(S\) to \(S'\).
\item If some nonempty subset of the weights
\(1,-9,\ldots,(-9)^{k-1}\) is assigned to the \(k\) positions,
allowing repetitions of positions, and \(b_i\) is the sum
assigned to position \(i\), then
\[
                   q\mid\sum b_i A_i
       \quad\Longleftrightarrow\quad b_i=c_i\quad(1\le i\le k).
\]
\item The vector \((z_2,\ldots,z_k)\) avoids any given finite
list of proper algebraic subsets of \(\mathbb A^{k-1}\)
defined by rational polynomials.
\end{enumerate}
\end{lemma}

\begin{proof}
Use the open cone \(q>0,\ A_i>\Delta Dq\) for all \(i\).
It contains the point with \(q=1\), all \(z_i=a\) for
\(i\ge2\) and \(z_1=a+m(H_k+n)\). Take a box in the cone with side lengths
proportional to \(N\), by dilating a fixed small box in its
interior. All forms are positive and comparable to \(N\).
Their linear parts are pairwise nonproportional, as in
Lemma~\ref{lem:identity50}.

\paragraph{Local conditions.}
Choose \(q\) in a unit class modulo \(m\) lifting \(\lambda\)
modulo \(f\), and require \(A_i\equiv aDq\bmod m\) for
\(i\ge2\). The formula for \(A_1\) gives the same condition
there. All forms are units modulo \(m\) and agree with
\(\lambda\bmod f\). Outside the imposed progressions, local
admissibility is elementary. At a prime \(p\nmid\Delta\) put
\(q=1\) and choose \(A_i\) avoiding \(0,\Delta D\) with
\(\sum c_i A_i=TD\bmod p\). Each weight is invertible and
\(p\ge11\), so after choosing all but two entries each of
the two remaining sets of weighted residues has more than
\(p/2\) elements. Their sum is the whole field, even if \(p\mid D\).

The maximal abelian subfield of each new normal closure is its
quadratic sign field. Its conductor is odd and squarefree,
since its discriminant is supported above \(10000\).
Its primitive character is the product of the Legendre
symbols at the conductor primes~\cite{Wash36}.
For every prime \(p\) of the conductor
of such a field, choose a nonzero residue for \(q\) so that
the combined sign character is \((-1)^{d_j-1}\).
These choices are compatible by coprimality. At each of these
primes \(D\) is an invertible square. Require \(z_i,z_i-\Delta\)
to be nonzero squares modulo \(p\), so all forms have the
same quadratic character as \(q\). The sum
\(\sum c_i z_i=T\) can still be imposed. To see this, choose
all but two entries and solve the linear equation for the last
one in terms of the penultimate. We require at most four
nonconstant linear factors in a single variable to be nonzero
squares.

In detail, leave positions one and two to the end. As functions
of \(z_2\) the four factors have slopes \(1,1,9,9\).
All slopes are squares. Even when two roots coincide we may
therefore normalise to monic factors and keep just one copy.
For \(h\le4\) distinct roots in the set \(J\), the number of
choices is at least
\[
 2^{-h}\sum_{u\bmod p}\prod_{b\in J}(1+\chi(u-b))-h
                   \ \ge\ p/16-3\sqrt p-4>0 .
\]
Here \(\chi\) is the quadratic character and we used the Weil
bound for each nonempty product~\cite[Theorem 5.41]{LN}.
This explains the negative square in the choice of weights.

\paragraph{Prime values with prescribed Frobenius.}
Combine the progressions. In the compositum of normal closures
take the conjugacy class given by \(\mathcal C\) and a full
cycle in each symmetric group. Its maximal abelian field is
the compositum of the individual abelian fields, by the direct
product condition. At the conductor our classes agree with the
specified Frobenius. Parametrise the independent variables in
the progressions and apply the unconditional Chebotarev
constellation theorem of Frei and Tinkov\'a~\cite[Theorem 1.4
and (1.15)]{FT50}. The transformed forms still have finite
complexity. At the abelian conductor every form lies in an
allowed unit class. Away from that conductor the local factors
are positive by the tests above. Outside a finite set they are
\(1+O(p^{-2})\) by pairwise independence of the linear parts.
The product is positive. Proper prime powers have total weight
\(O(N^{k-1/2}(\log N)^{2k+2})\), by counting their values on
one form and bounding each fibre by \(O(N^{k-1})\).
Consequently there are
\[
                    \gg N^k/(\log N)^{2k+1}
\]
prime tuples. All constants may depend on the fixed step data.
We may exclude equalities of different forms, a cost of
\(O(N^{k-1})\).

\paragraph{Removing unintended entries.}
For a rational entry \(x\) in the enlarged list,
\(x/\Delta+(1-x/\Delta)=1\) uses at most a fixed number
of primes of size \(O(N)\). Lemma~\ref{lem:rad36} gives
\(N^{o(1)}\) as an upper bound for every absolute exponent.
The signs and exponents for \(x,x-\Delta\) give only
\(N^{o(1)}\) choices, since the number of positions is fixed.
After replacing the new positions by the forms, each
nonidentity gives a nonzero polynomial of degree \(N^{o(1)}\)
on clearing denominators. A nonzero polynomial of degree \(l\)
vanishes at \(O((l+1)N^{k-1})\) points of the box, by induction
on the dimension or the polynomial grid bound. Thus all these
exclusions together cost \(N^{k-1+o(1)}\).

In an identity with constant functions no new prime occurs,
by unique factorisation of the pairwise nonproportional forms.
Lemma~\ref{lem:identity50} lists the nonconstant possibilities.
Every \(z_i\) reduces to one modulo three, and
\(\Delta-z_i\) reduces to minus one. This gives (i).
For (ii), apply Lemma~\ref{lem:projective50} in each of the
finitely many fields. Each of its finitely many exceptional
entries uses only finitely many primes in the ideals of the two
units. Once all new primes exceed these primes the higher-degree
lists cannot change.

\paragraph{Proper subsums and algebraic exclusions.}
For a fixed assignment let \(b_i\) be as in (iii).
If \(q\mid\sum b_i A_i\), the integer \(\sum b_i A_i/q\)
lies in a fixed bounded interval on the box. Each possible
integer gives a proper hyperplane unless
\(b_i=b_1 c_i\) for every \(i\), by substitution for \(A_1\).
The vector \(b\) cannot be zero since no nonempty sum of
distinct signed powers of nine is zero. As
\[
       |b_1|H_k=\sum |b_i|\le H_k ,
\]
proportionality requires \(|b_1|=1\) and use of every weight.
Their sum \(C_k\ne0\) forces \(b_1=1\). Moreover a prescribed
subset sum determines its subset, by comparing the largest
power at which two subsets differ. Thus \(b_i=c_i\) requires
exactly the assignment in the original order. Conversely that
assignment always works. The total removal costs
\(O(N^{k-1})\). The same bound suffices for (iv), since
\(z_2,\ldots,z_k\) are algebraically independent and each test
can be cleared of denominators.

For effectivity, enumerate candidates and compute the finite
unit lists by the method at the beginning of
Section~\ref{sec:descent50}. Field degrees of the entries and
all remaining conditions are decidable. The count proves
termination. We need neither an effective threshold in the
prime asymptotic nor a computable list in
Lemma~\ref{lem:projective50}.
\end{proof}

\section[Exact counts in every arity]{One support for all dimensions and many fields}
\label{sec:many50}

Use the data of Sections~\ref{sec:descent50} and~\ref{sec:select50}.
For \(C\subseteq\mathbb N\) let \(W^C_{i,e}\) be the set of
distinct numbers printed by deterministic oracle program \(i\)
on input \(e\). We fix a universal enumeration with effective
padding of program indices. Use the pairing
\[
        n(i,e)=(i+e)(i+e+1)/2+e .
\]
The dependence in~\eqref{eq:arr50} is polynomial in \(n\).
If integral coefficients in \(i,e\) are wanted, multiply the
equation by four after substitution. This does not affect zeros
in characteristic zero.

\subsection{Selecting the fields}

\begin{lemma}\label{lem:field50}
Given the base field \(K\), the finite list of extra fields
in Lemma~\ref{lem:select50} and the current finite support \(S\),
one can append an extra field of any degree \(r\ge2\)
and any signature \((r_1,r_2)\) with \(r_1+2r_2=r\),
retaining all the hypotheses of that lemma.
\end{lemma}
\begin{proof}
Use a monic integral polynomial of degree \(r\). At every prime
of \(S\), every prime up to \(10000\) and every prime dividing
\(\Delta\), the discriminant of \(L_0\) or an earlier polynomial
discriminant, prescribe a monic irreducible reduction of degree
\(r\). These reductions are separable. At two further large
primes prescribe squarefree factorisation patterns
\((r-1,1)\) and \((2,1,\ldots,1)\), respectively, for \(r\ge3\).
All choices can be made by finite field arithmetic.
The Chinese remainder theorem fixes classes of the coefficients
modulo one integer. To realise the signature take a real monic
polynomial \(P\) of the required signature with simple roots.
Approximate the nonleading coefficients of \(B^rP(X/B)\)
by integers in the required classes with bounded errors.
After rescaling these polynomials converge coefficientwise
to \(P\), so for large \(B\) their signatures are correct.
Search and test exactly, for example by real root counting.

Irreducibility gives transitivity. A cycle of length \(r-1\)
makes the group doubly transitive, and the conjugates of the
transposition are then all transpositions. Thus the group is
\(S_r\), also clear for \(r=2\). Each earlier support prime
is inert. The new splitting field and the previous compositum
have disjoint sets of ramified finite primes, so their intersection
is unramified everywhere at finite primes. Minkowski's discriminant
bound makes the intersection \(\Q\). Since both extensions are
Galois this gives the required linear disjointness.
\end{proof}

For a set of rational primes \(S\) and an order \(\mathcal O\)
put \(\mathcal O_S=\mathcal O[1/p:p\in S]\).
We state the simultaneous assertion with an explicit distinction
between the initial field and the fields added later.

\begin{theorem}\label{th:joint50}
Let \(K\) be any number field admitting an inert prime.
Given any computable nondecreasing unbounded function
\(b:\mathbb N\to\mathbb N\), one can effectively construct a
recursive support \(\Omega\) of inert primes with
\[
  \#\{p\in\Omega:p\le t\}\le b(t)\quad(t\in\mathbb N),
       \qquad\sum_{p\in\Omega}p^{-\eta}<\infty\quad(\eta>0).
\]
There are subsets \(S_C\subseteq\Omega\) and a computable
sequence of further fields, independent of \(C\), with the
following properties.
\begin{enumerate}
\item Membership of \(p\) in \(S_C\) is a constant or a test
of one bit of \(C\), with this rule computable from \(p\).
Conversely a computable injection reduces \(C\) to \(S_C\).
\item For \(L=K,\Q\), every order \(\mathcal O\) of \(L\),
all \(k\ge2\) and \(n=n(i,e)\),
\begin{equation}\label{eq:joint50}
 X_{k,n}(\mathcal O_{S_C})=X_{k,n}(R_{S_C}),\qquad
       \# X_{k,n}(R_{S_C})=\#W^C_{i,e}.
\end{equation}
Every infinite subset of the indicated points is Zariski dense
in \(X_{k,n}\).
\item The further fields include infinitely many mutually
nonisomorphic fields of every degree \(r\ge2\) and every
signature, with normal group \(S_r\). All primes of \(\Omega\)
are inert in each. In each further field \(L\), the same
conclusions in (ii) hold for \(n\) above a computable bound
depending only on its place in the construction, independent of
\(C,k\) and the order.
\end{enumerate}
\end{theorem}

\begin{proof}
Dovetail all programs and inputs and branch at each fresh
oracle question, recording the finite sequence of questions
and answers. On a repeated question reuse its answer.
At each first printing of a value on a path issue a request
with the finite history through that printing, for each
\(k\ge2\) in turn by dovetailing. Each finite event for each
arity is processed exactly once. For fixed \(C,i,e,k\)
there is one request with correct answers per distinct output.

Start with empty master support. A request uses one application
of Lemma~\ref{lem:select50} per recorded question and one
final application. These applications are consecutive.
Number all applications by \(s=1,2,\ldots\).
Before each one append a field by Lemma~\ref{lem:field50},
running through degrees and signatures with infinite repetition.
They are mutually nonisomorphic since their nontrivial normal
closures are linearly disjoint. In each application take
\(S\) to be the current master support and require all new
primes to exceed the old ones, \(2^{s^2}\), and a bound
ensuring that \(b\) at the smallest new prime is at least
the total number of primes selected through this application.
Adjoin all its primes to the master support. Its limit
\(\Omega\) meets both sparseness requirements. For the series,
if request arities grow arbitrarily fast, also impose
\(\min p>(2k+1)^s\) on the new primes at step \(s\).
Together the two lower bounds give a summable majorant
\(2^{-\eta s^2/2}\) for the contribution of each sufficiently
late step. In arity \(k\), avoid at step \(s\) the zeros
of the first \(s\) nonzero rational polynomials in \(k-1\)
variables in a fixed enumeration.

For a question with recorded answer \(C(j)=a'\), take
\(k=2,n=0,D=1\). Designate \(q\) for the question,
include it in \(S_C\) precisely when the answer is correct
and permanently omit the other four primes. For the final
application use the requested \(k,n(i,e)\) and
\[
         D=\left(\prod_{\text{questions of this request}} q
                \right)^{2\varphi(f)}
\]
with \(\varphi(1)=1\) and the empty product one. This is a
square congruent to one modulo \(f\). Include all \(2k+1\)
final primes unconditionally. The choices of the primes
never consult \(C\). Simulating through application \(p\)
decides the role of a proposed prime \(p\). There are infinitely
many applications, since some programs always print.
For the reverse injection use the program that asks its input
and prints just on the yes branch. Find the prime of the
recorded yes answer in the request for \(k=2\), by simulation.

\paragraph{Why no mixed tuple can occur.}
The original rational unit list is empty because \(\Delta>2\).
Every member of the list over \(\Omega\) uses finitely many
primes. Thus Lemma~\ref{lem:select50}(i) gives exactly the
entries made at the successive steps. At a rational solution
every \(x_j\) is one of these entries. By~\eqref{eq:tag50}
its step has arity \(k\). Take the latest contributing step.
All earlier entries are integral at its prime \(q\).
Multiplying the weighted sum by \(Dq\) and reducing modulo
\(q\), one obtains the divisibility in
Lemma~\ref{lem:select50}(iii). That lemma forces every position
to come from this one step, in the intended order. Its sum
is \(T_k(n)\), strictly increasing in \(n\), so the input
also agrees.

Conversely each such tuple gives the prescribed coordinates.
In the corresponding order the exact least common denominator
of the \(k\) rational unknowns is
\begin{equation}\label{eq:den50}
 L=Dq\prod_{j=1}^k A_j B_j,\qquad
  Z_j=\frac{A_j-a_kDq}{m_kDq}\quad(j\ge2),\qquad
  V=\frac{(Dq)^{2k}}{\prod_j A_j B_j}.
\end{equation}
Indeed \(m_k\) cancels, and every \(A_j\) is prime to \(Dq\),
which is itself prime to \(m_k\). This also shows that different
steps give different points. No question step can survive,
and an output step survives exactly for a correct history.
This proves the rational count. Projection onto
\((x_2,\ldots,x_k)\) identifies \(X_{k,n}\) with the open
subset where all the indicated factors are nonzero.
The polynomial avoidance at successive steps proves density
of every infinite subset. This holds even over \(\overline\Q\),
by expanding the coefficients of a vanishing polynomial
in a rational basis of their span.

\paragraph{Passing to the fields.}
For the original field, the degree at least three list over
the master support never changes. Its initial entries cannot
meet the required congruences by Lemma~\ref{lem:ordinary50}.
Indeed for an algebraic integer a congruence modulo \(m_k\)
cannot be gained by inverting primes prime to \(m_k\).
Lemma~\ref{lem:quadratio50} therefore gives the assertion
over the maximal order, and hence over every order.

For a further field \(L\), compute its unit list on the
finite support \(S_*\) just before it was appended. After
this time every new entry of degree at least three is excluded
by the finite list tests. The field has no quadratic subfield
if \(r>2\), since the point stabiliser \(S_{r-1}\) is maximal
in \(S_r\). If \(r=2\), Lemma~\ref{lem:quadratio50} already
settles the assertion. For \(r>2\) take a solution using any
entry outside the early list. Each such entry is rational.
Use its latest contributing step as above. Early entries
are integral at this new \(q\), and reduction at a prime over
\(q\) still gives exactly the same divisibility of a rational
integer. Thus the solution uses only this new step.

It remains to bound the indices produced entirely by the
early list. In the list omit \(x=1\), which fails the required
congruence for every arity. For each remaining entry a necessary
condition at any prime \(\mathfrak p\) above five is
\[
       v_{\mathfrak p}(x-1)
             =v_{\mathfrak p}(5)(v_5(m_k)-1).
\]
The left side is fixed and the right side strictly increases
with \(k\). This gives a finite computable list of possible
arities. Enumerate the tuples of those sizes in the early
list and solve \(\sum c_j x_j=T_k(n)\) for \(n\).
A bound above all the nonnegative integral values works for
every order and every \(C\). This proves (iii).
\end{proof}

\begin{example}\label{ex:arr50}
Take \(K=\Q,\ f=1,\ k=2,\ n=0\). We have
\[
  \Delta=210,\quad m_2=5250,\quad a_2=1051,\quad
  T_2(0)=-8\cdot1051+10\cdot5250=44092.
\]
A choice of the five prime values with \(D=1\) is
\[
       q=37,\quad (A_1,A_2)=(1934137,33637),\quad
                   (B_1,B_2)=(1926367,25867).
\]
Their weighted sum \(A_1-9A_2=1631404\) is \(44092\cdot37\).
It gives
\[
     Z_2=-1/37,\qquad
     V=\frac{1874161}{3241825105533770139841}.
\]
In particular the primitive homogeneous representative in
three integers is
\[
 (-3241825105533770139841,\ 69343957,\ 119947528904749495174117).
\]
This calculation checks the assignment, the equation and the
denominators. It does not compute the full unit list on this
finite support.
\end{example}

\subsection{Removing the cutoff and passing to an infinite extension}

\begin{corollary}\label{cor:order50}
For every further field \(L\) of degree \(r\) in
Theorem~\ref{th:joint50}, one can compute \(h\ge0\)
such that every order contained in
\[
                    \Z+5^h\mathcal O_L
\]
satisfies (ii) at \emph{all} inputs after localisation at
\(S_C\). The displayed order has index \(5^{h(r-1)}\)
in \(\mathcal O_L\). The choice of \(h\) is independent
of \(C\) and \(k\).
\end{corollary}
\begin{proof}
For \(r=2\) take \(h=0\). Otherwise take an integral
basis beginning with one, which is possible because
\(\mathcal O_L/\Z\) is torsion free. For each nonrational
entry on the finite early list choose a nonzero coordinate
outside the first one. Its denominator is prime to five.
Take \(h\ge0\) larger than all their valuations at five.
No such entry belongs to the indicated localised order,
since all its nonfirst coordinates would have valuation
at least \(h\). No new entry of degree at least three is
subsequently admitted and \(L\) has no quadratic subfield.
Thus every \(x_i\) is rational. The basis gives the index.
\end{proof}

The finite lists also allow the orders to be nested.
An order in a finite layer must retain every element already
admitted in the preceding layers.

\begin{theorem}\label{th:tower50}
The construction of Theorem~\ref{th:joint50} can simultaneously
produce an infinite algebraic extension \(M/K\) and a ring
\(B\) of algebraic integers in \(M\) containing
\(\mathcal O_K\), with fraction field \(M\), such that
\begin{equation}\label{eq:tower50}
 X_{k,n}(B[1/p:p\in S_C])=X_{k,n}(R_{S_C})
                     \quad(k\ge2,\ n\ge0,\ C\subseteq\mathbb N).
\end{equation}
This holds also for every intermediate ring containing
\(R_{S_C}\) in the ring on the left.
The field \(M\) has a computable presentation in which
membership in \(B\) is decidable. For the empty oracle
the localised ring has decidable membership and decidable
solubility for one-variable equations with coefficients in
that ring.
\end{theorem}
\begin{proof}
Mark infinitely many of the steps of the construction, still
leaving infinitely many steps for each prescribed degree and
signature. At the \(j\)-th marked step adjoin a field \(E_j\)
of strictly increasing prime degree \(\ell_j>\max(2,d)\)
by Lemma~\ref{lem:field50}. Write
\[
 M_0=K,\qquad M_j=K E_1\cdots E_j,\qquad M=\bigcup_j M_j .
\]
Linear disjointness gives relative degree \(\ell_j\).
Each support prime is inert in \(M_j\), since the simultaneous
cycles of pairwise coprime lengths act transitively on the
product of the sets of embeddings. At every step include
each layer already formed in test (ii) of
Lemma~\ref{lem:select50}. No additional Frobenius condition
is needed. The argument excluding exceptional entries in
that proof works for any finite list of these layers, by
Lemma~\ref{lem:projective50}.

Let \(S_*\) be the master support just before the \(j\)-th
marked step. Compute \(\mathcal U_{M_j}(S_*)\).
No element outside \(M_{j-1}\) in \(M_j\) has degree
one or two over \(\Q\), since adjoining it to \(M_{j-1}\)
gives relative degree \(\ell_j>2\).
Consequently all possible entries outside \(M_{j-1}\)
in this layer, even at the end of the construction, lie
in this finite list. Here it is essential to test the list
starting with the step at which the layer is formed.

Set \(B_0=\mathcal O_K\). Extend a basis of
\(\mathcal O_{M_{j-1}}\) to an integral basis of
\(\mathcal O_{M_j}\), using the torsion-free quotient.
Choose \(h_j\ge h_{j-1}\), starting with \(h_0=0\),
strictly above the valuation at five of one nonzero new
coordinate for each entry outside the preceding field
on the computed list. Put
\[
 B_j=B_{j-1}+5^{h_j}\mathcal O_{M_j},\qquad
 B=\bigcup_{j\ge0} B_j .
\]
These are rings since the second summand is an ideal of
the maximal order. Each \(B_j\) has full rank and
\(B_j\cap M_{j-1}=B_{j-1}\), as
\(5^{h_j}\mathcal O_{M_{j-1}}\subseteq B_{j-1}\).
This intersection equality persists on localisation by
rational primes, by clearing denominators.

Each solution is in a finite layer. Every \(x_i\) in that
layer belongs to the localised order there and is a unit
together with \(x_i-\Delta\). The choice of \(h_j\)
puts it in the preceding field, since five is never
inverted. The formulas for \(Z_i,V\) and the intersection
equality descend the point by one layer. Iterating proves
\eqref{eq:tower50} by the base-field case.
The intermediate-ring assertion follows by inclusion.

Number-field arithmetic and the explicit inclusions give
a computable presentation by reducing each element to its
first layer. The intersection equalities reduce membership
to coordinates in one finite lattice, allowing precisely
the indicated denominator primes after localisation.
For a polynomial of positive degree \(u\), pass to a layer
containing its coefficients after which all relative
degrees exceed \(u\). At the first later layer containing
a new root, adjoining that root to the preceding field
would have degree both greater than \(u\) and at most
\(u\). Factorisation at the chosen layer and the membership
test thus decide the question. Constant polynomials are
immediate.
\end{proof}

The order restrictions in this argument only concern the
prime five. The proof makes no assertion that \(B\) is
integrally closed.

\subsection{An early exception in a totally real sextic field}

\begin{proposition}\label{prop:exception50}
Take \(K=\Q\) and \(f=1\) in Theorem~\ref{th:joint50}.
There are choices in its construction for which a further
field \(L\) is totally real of degree six with normal group
\(S_6\), and an index \(n=n(i,e)\) satisfies
\[
 \#W^C_{i,e}=\#X_{2,n}(R_{S_C})=1,\qquad
 \#X_{2,n}(A_{S_C}(L))\ge2
\]
for every oracle \(C\). The index can be made arbitrarily
large by varying the construction. Thus the inertness and
discriminant conditions for appending a field do not by
themselves imply the assertion for every index in its
localised maximal order.
\end{proposition}

\begin{proof}
Choose a program \(i\) which prints a single value without
asking any question on any input. Process its request for
\(k=2\) on a chosen input \(e\) first, then use the ordinary
dovetailing with that request omitted. As prescribed in
Theorem~\ref{th:joint50}, append an initial auxiliary field
by Lemma~\ref{lem:field50} before the first application of
Lemma~\ref{lem:select50}. Here \(D=1\). In the local choice
for \(q\) in that lemma take \(q\equiv1\bmod m_2\).
This is allowed since \(f=1\), and the auxiliary sign
conductor is coprime to \(m_2\). Require all new primes
to exceed \(10000\) in addition to the stated bounds.
The five primes
\[
     S_*=\{q,A_1,A_2,B_1,B_2\}
\]
are all one modulo six, since \(6\mid\Delta\), \(6\mid m_2\)
and \(a_2\equiv1\bmod6\). They belong to every \(S_C\).
With \(T=T_2(n)\) the selected entries
\(z_j=A_j/q\) satisfy \(z_j>\Delta\) and \(z_1=T+9z_2\).
Both \(z_j\) and \(z_j-\Delta\) are units of \(R_{S_*}\),
and \((z_2-a_2)/m_2\in R_{S_*}\).

We construct \(L\) for the next application. Let \(\mathcal P\)
contain the primes of \(S_*\), all primes up to \(10000\),
and the prime divisors of \(\Delta\) and of the initial
auxiliary polynomial discriminant. Take two further primes
\(\ell,p\) outside this finite set, with \(\ell\equiv1\bmod5\).
For a positive integer \(b\) divisible by \(m_2\), set
\[
   x_2(Y)=z_2+bY,\qquad x_1(Y)=z_1+9bY,\qquad
   u_{j,h}(Y)=\frac{x_j(Y)-h}{z_j-h}
          \quad(j=1,2,\ h=0,\Delta).
\]
Choose \(b\) so that the four slopes of the \(u_{j,h}\)
are integers divisible by the squares of all primes in
\(\mathcal P\cup\{\ell,p\}\). This requires only clearing
finitely many rational denominators and multiplying by
fixed integers. Put
\[
  U(Y)=\prod_{j,h}u_{j,h}(Y),\qquad
  P(Y)=Y^6+U(Y)(cY+d).
\]
Then \(U\equiv1\) modulo each of these prime squares.
Thus the Chinese remainder theorem on \(c,d\) permits
all the following reductions simultaneously.

\begin{enumerate}
\item At \(r\in S_*\) take \(P\equiv Y^6-g_r\bmod r\),
where \(g_r\) generates \(\mathbb F_r^\times\). For a
root \(\alpha\), Frobenius sends \(\alpha\) to
\(g_r^{(r-1)/6}\alpha\), an orbit of length six.
Thus the reduction is irreducible.
\item At \(r\in\mathcal P\setminus S_*\) take
\(Y^6+Y\) for \(r=2,3\), and \(Y^6+1\) otherwise.
The first polynomial has derivative one in either
characteristic. The second has no common root with
\(6Y^5\). All reductions are separable.
\item At \(\ell\) take \(Y(Y^5-g_\ell)\), with \(g_\ell\)
a generator. The same Frobenius calculation gives a
five-cycle.
\item Modulo \(p^2\) prescribe \(Y^6-6Y+5+p\).
Modulo \(p\) the only multiple root is one, since
\(Y^5=1\) reduces the polynomial to \(5(1-Y)\).
Its multiplicity is two since \(30\ne0\bmod p\).
By Hensel factorisation the quadratic factor shifted
to this root reduces to \(Y^2\) in the shifted variable.
Its constant term has valuation one since \(P(1)\)
does and the complementary factor is a unit at one.
It is therefore Eisenstein. The complementary factor
has separable reduction and splits over an unramified
extension. Inertia consequently contains a transposition.
\end{enumerate}

We can also require six real roots. Keep \(d\) fixed and
let \(c\) tend to positive infinity in its progression.
Then \(P(Y)/c\) converges coefficientwise to \(YU(Y)\).
This has five distinct simple real roots. Indeed the four
roots of \(U\), in the \(x_2\) coordinate, are
\(0,\Delta,-T/9,(\Delta-T)/9\), and \(Y=0\) gives
\(x_2=z_2>\Delta\). Five disjoint intervals with opposite
endpoint signs therefore yield five real roots of \(P\)
for large \(c\). The sixth is real as well by conjugation,
and separability follows from the reductions.

For any root \(\theta\) let \(L=\Q(\theta)\).
Irreducibility, the five-cycle and the transposition give
\(S_6\) as in Lemma~\ref{lem:field50}. All primes of
\(S_*\) are inert, and the polynomial discriminant avoids
\(\mathcal P\). The same disjoint-ramification argument
as in that lemma gives the required linear disjointness.
Thus this is an allowed further field, and the construction
can continue with it on the list.

Finally, each \(u_{j,h}=1+\lambda Y\) has \(\lambda\ne0\)
integral and satisfies
\[
  N_{L/\Q}(1+\lambda\theta)
       =\lambda^6 P(-1/\lambda)=1 ,
\]
because \(U(-1/\lambda)=0\). All four values are therefore
ordinary units. It follows that \(x_j(\theta)-h\) are
units of \(A_{S_*}(L)\), while
\[
  x_1(\theta)=T+9x_2(\theta),\qquad
  \frac{x_2(\theta)-a_2}{m_2}
      =\frac{z_2-a_2}{m_2}+\frac{b}{m_2}\theta
        \in A_{S_*}(L)\setminus\Q .
\]
Taking \(V\) to be the reciprocal of the product of the
four units gives an additional point of~\eqref{eq:arr50}.
It persists under every later enlargement of the support.
The rational point count remains one by
Theorem~\ref{th:joint50}(ii). Taking \(e\) large proves
the assertion about the index. This example leaves open
whether a more restrictive field selection could avoid
all early exceptions.
\end{proof}

\subsection{Geometry and integer representatives}

\begin{corollary}\label{cor:exactarity50}
For the recursive support obtained with the empty oracle,
and over every order in every field listed in
Theorem~\ref{th:joint50}, each computably enumerable set
has a representation by~\eqref{eq:arr50} with exactly one
solution at members and none elsewhere. For each such field
one program index works simultaneously for all \(k\ge2\).
The decision problem in one variable over each of these
rings is decidable. In every arity \(k\ge2\) the set of
indices \(n\) giving Zariski dense points is
\(\Pi^0_2\)-complete.
\end{corollary}
\begin{proof}
Use a program printing zero only on observing the enumeration
of its input, and pad its index beyond the field cutoff.
For a single variable, factor the nonzero polynomial over
the field. In an integral basis of the order a root is in
the ring if and only if each rational coordinate has all
denominator primes in the recursive support. The zero
polynomial is immediate.

Over the rationals density here is equivalent to infinitely
many outputs. This is \(\Pi^0_2\)-complete, since for a
decidable predicate \(B(e,j,t)\) one can print \(s\) as soon
as witnesses \(t\) have been found for every \(j<s\).
Infinitely many outputs are equivalent to
\(\forall j\,\exists t\,B(e,j,t)\). In the other direction
use the condition that for each \(s\) some finite stage has
at least \(s\) distinct outputs. In the further fields only
finitely many indices could change, which does not affect
the classification. In the reduction one can again use
padding.
\end{proof}

\begin{proposition}\label{prop:degree50}
Each \(X_{k,n}\) is smooth, geometrically integral and
rational. Every morphism from the affine line over
\(\mathbb C\) to \(X_{k,n}\) is constant. The degree \(2k+1\)
is minimal among hypersurfaces isomorphic to \(X_{k,n}\)
over \(\mathbb C\).
\end{proposition}
\begin{proof}
The open set in the proof of Theorem~\ref{th:joint50}
has complement the \(2k\) distinct hyperplanes of
Lemma~\ref{lem:identity50}. The coordinates \(x_i\)
are units and therefore constant on any affine line.
They determine the point. The \(2k\) displayed linear
factors are independent units modulo constants by unique
factorisation. A degree \(l\) integral affine hypersurface
of positive dimension has unit rank at most \(l-1\)
over the algebraically closed ground field. Indeed on the
normalisation of the projective closure the hyperplane at
infinity pulls back to a divisor of degree \(l\) with at
most \(l\) components, by finiteness and the projection
formula. Divisors of units are supported there and have
degree zero. Their kernel consists of constants, by normality
and properness~\cite{Hartshorne}. Hence \(l\ge 2k+1\).
\end{proof}

\begin{theorem}\label{th:hom50}
There is a single recursive support \(S\) with the sparseness
bounds of Theorem~\ref{th:joint50} such that, simultaneously
for \(k\ge2\) and \(n=n(i,e)\), the homogeneous equation
\begin{equation}\label{eq:hom50}
 t^{2k+1}F_{k,n}(z_2/t,\ldots,z_k/t,v/t)=0
\end{equation}
has exactly \(\#W^\varnothing_{i,e}\) integer solutions
with \(t\) a product of \(2k+1\) distinct primes of \(S\).
The other \(k\) integers are unrestricted. Every solution
so counted is primitive. In particular this gives a ternary
quintic and a quaternary septic. If the restriction on \(t\)
is replaced by positivity and primitivity alone, every input
has infinitely many solutions.
\end{theorem}
\begin{proof}
Run the construction only on actual empty-oracle computations
with all queries answered negatively. There are no question
steps and \(D=1\). The same proofs apply. By~\eqref{eq:den50}
the least common denominator of each point is a product of
exactly \(2k+1\) distinct support primes. This denominator
must divide the positive \(t\) in any representative.
It therefore equals \(t\) under the stated restriction.
The converse is minimal clearing of denominators.
Without the restriction the rational open set of
Proposition~\ref{prop:degree50} has infinitely many rational
points and each has its primitive representative with
positive last coordinate.
\end{proof}

In particular the restriction in~\eqref{eq:hom50} is a genuine
condition on a coordinate. It has not been eliminated in the
three- or four-integer problem.

\section[Extra integral points in large degrees]{Creating integral points before any primes are inverted}
\label{sec:force50}

The sextic example started from a rational point.
In large degrees we can start even from an empty set of
rational points over the prescribed subring. We prove a
simultaneous result for any finite collection of inputs,
including inputs representing programs that never print.

\begin{theorem}\label{th:force50}
Fix the parameters \(d,f,\Delta\) of
Definition~\ref{def:arr50}. Let \(\mathcal E\) be a finite
nonempty set of pairs \((k,n)\), \(k\ge2,\ n\ge0\).
Let \(J\ge1\) and let \(\mathcal P\) be a finite set of
rational primes. For every sufficiently large multiple \(r\)
of a computable positive integer, one can construct a
totally real field \(L\) of degree \(r\) with normal group
\(S_r\), given by a monic irreducible polynomial with
discriminant prime to all primes in \(\mathcal P\), such that
\[
    p\text{ is inert in }L\quad(p\in\mathcal P),\qquad
    \# X_{k,n}(\mathcal O_L)\ge J\quad ((k,n)\in\mathcal E).
\]
Each of the exhibited points generates \(L\) over \(\Q\).
For each pair one can also require its points to avoid any
given finite list of proper closed subsets of \(X_{k,n}\)
defined over \(\Q\).
\end{theorem}

Here \(d\) in the coefficients remains the degree of the
original field \(K\). Replacing \(d\) by the new degree
\(r\) would change the statement. In particular
Lemma~\ref{lem:ordinary50} applies with the original degree
only. Our construction will require \(r\) to be highly
divisible. We first give the interpolation argument.

\begin{lemma}\label{lem:force50}
Let \(u_i(Y)=a_i+b_iY\) for \(1\le i\le s\) be primitive
integral linear polynomials with \(b_i\ne0\) and pairwise
distinct roots. Suppose all the \(b_i\) are divisible by
every prime in a finite set \(\mathcal D\)
containing two designated auxiliary primes and at least
one other prime.
For every sufficiently large multiple \(r\) of a computable
positive integer there is a monic irreducible \(P\in\Z[Y]\)
of degree \(r\) with all roots real and group \(S_r\)
such that for any root \(\theta\)
\[
           N_{\Q(\theta)/\Q}\big(u_i(\theta)\big)=1
                        \quad(1\le i\le s).
\]
The polynomial can be required to have separable reduction
at the two auxiliary primes and irreducible reduction at
every other prime in \(\mathcal D\).
\end{lemma}

\begin{proof}
Include the point at infinity in the interpolation data,
using the primitive vectors
\[
     v_0=(1,0),\qquad v_i=(-a_i,b_i),\qquad
     D_*=\prod_{0\le i<j\le s}|\det(v_i,v_j)|>0 .
\]
Let \(r\) be even with \(r/2\) a sufficiently large
multiple of \(\varphi(D_*)\). The binary form
\[
                   H(Y,Z)=Y^r+Z^r-(YZ)^{r/2}
\]
takes the value one modulo \(D_*\) at each \(v_i\).
Indeed at each prime power dividing \(D_*\) at least
one coordinate is a unit. Each unit raised to \(r/2\)
is one modulo this prime power, and each nonunit raised
to \(r/2\) is zero for large \(r\).

Choose integral linear forms \(l_i\) with \(l_i(v_i)=1\).
With \(v=(Y,Z)\) put
\[
 H_0(v)=H(v)+
  \sum_{i=0}^{s}
  \frac{1-H(v_i)}{\prod_{j\ne i}\det(v_i,v_j)}
       l_i(v)^{r-s}\prod_{j\ne i}\det(v,v_j).
\]
The fractions are integers since every denominator divides
\(D_*\). This is homogeneous of degree \(r\) and
\(H_0(v_i)=1\) for every \(i\). In particular
\(P_0(Y)=H_0(Y,1)\) is monic. We are free to take
\[
       U(Y)=\prod_{i=1}^s u_i(Y),\qquad
       P(Y)=P_0(Y)+U(Y)G(Y),\qquad \deg G\le r-s-1 .
\]
For even \(r\) the value \(b_i^rP(-a_i/b_i)=1\)
gives exactly the required norm once \(P\) is irreducible.

\paragraph{Choosing the reductions.}
At each \(p\in\mathcal D\) the reduction of \(U\)
is a nonzero constant. We can therefore prescribe any monic
reduction of degree \(r\) agreeing with \(P_0\) in its first
\(s\) coefficients below the leading term. In reciprocal
coordinates this means prescribing
\[
         X^r P(1/X)\equiv X^rP_0(1/X)\pmod {X^{s+1}} .
\]
The right side has constant term one. In every invertible
residue class modulo \(X^{s+1}\) over \(\mathbb F_p\)
there is a monic irreducible of every sufficiently large
degree. Indeed the prime polynomial theorem in arithmetic
progressions~\cite[(3)]{BBSR50} gives, for degree \(a\),
\[
      \frac{p^a}{a(p-1)p^s}
             + O_s(p^{a/2}/a).
\]
The estimate is uniform over this finite set of classes.

Away from the two auxiliary primes choose such a reciprocal
irreducible of degree \(r\). At the first auxiliary prime
take a linear factor with constant term one times an
irreducible of degree \(r-1\), dividing the prescribed
class by that linear factor before choosing the irreducible.
At the second take a linear factor and an irreducible
quadratic, both with nonzero constant term, and choose the
remaining irreducible of degree \(r-3\) in the quotient
class. All products have constant term one, so reversing
coefficients gives the desired monic reductions. Reversal
preserves factor degrees here. Choose \(G\) by the Chinese
remainder theorem on its coefficients.

We have irreducibility, an \((r-1)\)-cycle, and an element
of cycle type \((r-3,2,1)\). Its \((r-3)\)-rd power is
a transposition since \(r\) is even. The group is \(S_r\)
as in Lemma~\ref{lem:field50}. To obtain real roots, add to
\(G\) a large positive multiple of
\[
      \left(\prod_{p\in\mathcal D}p\right)G_1(Y)
\]
where \(G_1\) is an integral polynomial of degree \(r-s-1\)
with distinct integer roots avoiding the roots of \(U\).
After division by that multiple the limit has \(r-1\)
simple real roots. Opposite signs on disjoint small intervals
and conjugation give all \(r\) roots real. All choices are
effective by finite search and exact tests.
\end{proof}

\begin{example}\label{ex:force50}
For a small example of Lemma~\ref{lem:force50} use
\(u_1=30Y+1,\ u_2=30Y-1\) and \(P_0=Y^{12}\).
The two interpolation values already hold in degree twelve.
Let \(G_0\) have coefficient vector in increasing order
\((23,8,24,24,0,0,24,6,6,23)\) and put
\[
 P(Y)=Y^{12}+(900Y^2-1)
       \left(G_0(Y)+300000000\prod_{j=1}^9(Y-j)\right).
\]
Modulo \(2,3,5\) the respective irreducible factor degrees
are \((12),(1,11),(1,2,9)\). There are sign changes on
the eleven intervals of radius \(1/100\) centred at
\(-1/30,1/30,1,2,\ldots,9\). Thus the field is totally
real with group \(S_{12}\). Direct substitution gives
\(30^{12}P(\pm 1/30)=1\). The source file
\texttt{checks/check\_force50.py} verifies the factorizations
by trial division and the signs by exact rational arithmetic.
This is an example of two units at distance two, independent
of the larger distance in Definition~\ref{def:arr50}.
\end{example}

\begin{proposition}\label{prop:affineunits50}
Take any finite nonempty list of systems of nonconstant
integral affine linear forms on affine spaces of positive
dimension. Suppose that for each system and each rational
prime \(p\) there is a vector modulo \(p\) on which none
of its forms vanishes. For any finite set of prescribed
inert primes, and for every sufficiently large multiple
of a computable positive integer, there is a totally real
field of that degree with symmetric normal group in which
each system takes simultaneous unit values at an integral
vector generating the field. One may prescribe finitely
many proper rational closed subsets to avoid for each
vector. One may also take arbitrarily many copies of
each system and require distinct vectors for these copies.
\end{proposition}
\begin{proof}
Repeat the systems as requested. Enlarge the prescribed
set to be nonempty, adjoin two further auxiliary primes,
call the resulting set \(\mathcal D\), and write
\(P_*=\prod_{p\in\mathcal D}p\).
For each copy choose a nonzero integral direction \(w\)
such that the linear part of every form in that copy is
nonzero on \(w\). This excludes just finitely many proper
hyperplanes. On the line
\[
                   z=t+P_*wY
\]
the forms have fixed nonzero slopes, each divisible by
\(P_*\). For every prime dividing at least one slope in
this copy, choose an intercept \(t\) modulo that prime
at which all forms are nonzero. By the hypothesis and
the Chinese remainder theorem the permitted intercepts
contain a full lattice coset. Each resulting univariate
form is primitive.

For each prescribed proper closed subset choose a nonzero
polynomial vanishing there and require it not to vanish
at \(t\). Choose distinct intercepts for repeated copies.
This is possible by Zariski density of the lattice cosets,
and effective by search. The restricted polynomials are
nonzero in \(Y\). Among the primitive linear forms on all
the lines, two with the same root differ by a sign. Keep
just one representative of each root.

Apply Lemma~\ref{lem:force50} to these representatives,
taking \(r\) also larger than the degrees of all the
restricted polynomials. No such polynomial vanishes at
a root \(\theta\) of the resulting irreducible polynomial,
so \(z=t+P_*w\theta\) meets all avoidance conditions.
It generates the field because some coordinate of \(w\)
is nonzero. All the form values are units, including
those omitted up to sign. Distinct intercepts yield
distinct vectors, since \(\theta\notin\Q\).
The defining polynomial has separable reduction at every
prescribed prime, and is irreducible there.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:force50}]
For each \((k,n)\) take \(J\) copies of the system of
\(2k\) affine forms \(x_i,x_i-\Delta\) in \(Z_2,\ldots,Z_k\).
At primes dividing \(\Delta\) all forms are one modulo that
prime. At each other prime \(p\ge11\), the \(x_j\) for
\(j\ge2\) are free modulo \(p\). Choose them avoiding
\(0,\Delta\) in such a way that \(x_1\) also avoids these
two values. After all but \(x_2\) have been chosen,
at most four residues are forbidden.

The projection onto the \(Z_j\) identifies \(X_{k,n}\)
with a principal open subset of affine space. The closure
of the image of any prescribed proper closed subset is
therefore proper. Apply Proposition~\ref{prop:affineunits50}
with these exclusions. We may include
\(5^{\max_{(k,n)\in\mathcal E} b_k}\) in the required
divisor of \(r\). The reciprocal of the product of the
units gives \(V\) in \(\mathcal O_L\), as required.
\end{proof}

\begin{corollary}\label{cor:bad50}
The support and further fields in Theorem~\ref{th:joint50}
can be chosen so that for every finite nonempty list of
pairs \((k,n)\) and every \(J\), infinitely many of the
further fields simultaneously have at least \(J\) points
over their rings of integers for each listed pair.
In particular no cutoff uniform in the further fields
works in this construction, even for solubility in two
variables. For the ring of all totally real algebraic
integers each \(X_{k,n}\) has Zariski dense points.
\end{corollary}
\begin{proof}
Reserve infinitely many unmarked steps, scheduling each
finite request infinitely often and still allowing every
degree and signature infinitely often. At these steps put
all primes to be avoided in Lemma~\ref{lem:field50} and
the current support into \(\mathcal P\). Use
Theorem~\ref{th:force50} to append the new field. The
disjointness proof of Lemma~\ref{lem:field50} applies and
the new field meets every requirement of the selection
lemma. The actual integral points persist after localisation
at every \(S_C\). A program that never prints has empty
rational solution sets over \(R_{S_C}\) at arbitrarily
large indices. Each such index can be included in a request.
This proves the failure of a uniform cutoff, while the
field-by-field bound of Theorem~\ref{th:joint50}(iii)
is unchanged.

For the density assertion choose a point outside any
prescribed proper rational closed subset by
Theorem~\ref{th:force50}. The set of all totally real
algebraic integer points is Galois stable. If a nonzero
polynomial function over \(\overline\Q\) vanished on the
set, its conjugates would also vanish. Their product over
a finite Galois field of definition would be a nonzero
rational polynomial function by geometric integrality,
a contradiction.
\end{proof}

The fields in the corollary vary with the finite request.
No single number field can realise every such request,
since already the equation in two variables has only
finitely many points over its ring of integers by the unit
equation theorem. The same equations can thus
distinguish programs over one fixed localised order and
lose that distinction when the allowed algebraic integers
vary through all the totally real fields.

\section*{Reproducing the examples}
The file \texttt{checks/check\_arrangement50.py} reproduces
Figure~\ref{fig:checks50} and Example~\ref{ex:arr50}
using integer arithmetic and exact rational arithmetic.
Run it with Python~3 with assertions enabled.
The output in \texttt{checks/arrangement50.json} includes
the prime values, the successful assignments and the primitive
integer representatives. These examples verify finite
identities only. They do not compute a complete unit list
or the infinite set of primes.

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}